\pdftrailerid{}
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1.03in,top=.87in,bottom=.91in]{geometry}
\usepackage{microtype,enumitem,fancyhdr,xcolor}
\usepackage[colorlinks=true,linkcolor=teal!60!black,citecolor=teal!60!black,urlcolor=teal!60!black]{hyperref}
\setlist[enumerate]{leftmargin=1.7em,itemsep=3pt,topsep=4pt}
\newtheorem{theorem}{Theorem}

\newcommand{\e}{\mathrm e}
\newcommand{\Lapl}{\mathcal L}

\newcommand{\sinc}{\operatorname{sinc}}

\newcommand{\paperheading}[1]{\thispagestyle{plain}\begin{center}{\Large\bfseries #1\par}\vspace{6pt}Robert Barritz\par Prepared with substantive AI assistance\par{\small Preprint $\cdot$ Version 1 $\cdot$ 25 November 2026}\end{center}}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\newcommand{\shorttitle}{Growth envelopes and windows for a positive Laplace pole}
\hypersetup{pdftitle={Growth envelopes and windows for a positive Laplace pole},pdfauthor={Robert Barritz}}
\DeclareMathOperator*{\esssup}{ess\,sup}
\begin{document}
\paperheading{\shorttitle}
\noindent\textbf{Abstract.}
A positive residue contributes a constant to a Laplace inverse. How large a local interval is needed to see that constant when the inverse can grow and change sign? For an eventually nondecreasing log-envelope \(\phi\), all sufficiently late unit intervals detect the residue in finite quadratic type exactly when \(\phi(u)=o(\sqrt u)\), and in minimal quadratic type exactly when \(\phi(u)=O(\sqrt u)\). For concave sublinear log-envelopes and a regularly varying vertical log-growth bound \(G\) of positive index, the critical width is \(R(U)=\phi(U)/G^{-1}(U)\). Universal detection holds exactly when \(H/R\to\infty\) in finite type, or when \(\liminf H/R>0\) in minimal type. Smooth counterexamples have an entire regular part and are uniformly negative on a subsequence of the prescribed windows.

\para{Assurance status}
The two theorems are provisional. Claude reconstructed both proofs in private Revision~1 and GPT reconstructed them in the Version~1 review copy. Exact calculations check finite polynomial identities, bounds and choices of parameters. The limiting arguments still need separate mathematical scrutiny. No human mathematical examination of these results is documented.

\section{The threshold for a unit interval}
Let \(f\) be real and locally integrable on \([0,\infty)\). Assume absolute convergence of its Laplace integral on \(\Re z>0\), with
\begin{equation}\label{transform}
 \int_0^\infty f(u)\e^{-zu}\,du=\frac a z+E(z),\qquad a>0,\qquad E\text{ holomorphic on }\Re z>-d,\quad d>0 .
\end{equation}
Assume \(|f(u)|\le C\e^{\phi(u)}\) almost everywhere for some constant \(C\) and a given locally bounded function \(\phi\ge1\). For each compact interval \(J\subset(-d,\infty)\) put \(M_J(t)=\sup_{\sigma\in J}\log(1+|E(\sigma+it)|)\).
For a positive function \(G\) at infinity, \emph{finite \(G\)-type} means \(M_J(t)=O_J(G(|t|))\) on every such interval as \(|t|\to\infty\). In \emph{minimal \(G\)-type} the bound is \(o(G(|t|))\). Each function can have its own constants, strip width and onset.

For a positive width prescription \(H\), detection means
\begin{equation}\label{detect}
 \liminf_{U\to\infty}\ \esssup_{U\le u\le U+H(U)} f(u)\ \ge a .
\end{equation}
Thus for every \(\varepsilon>0\), every sufficiently late window contains a set of positive Lebesgue measure on which \(f>a-\varepsilon\). Detection is \emph{universal} if this holds for every \(f\) satisfying the hypotheses in the specified class.

\begin{theorem}[Unit windows]\label{unit}
Suppose \(\phi\) is eventually nondecreasing. Take \(H=1\) and \(G(t)=t^2\). Unit detection is universal in finite type if and only if \(\phi(u)=o(\sqrt u)\). It is universal in minimal type if and only if \(\phi(u)=O(\sqrt u)\).
When either condition fails there exists a real smooth example of the corresponding type with \(a=1\), \(E\) entire, and \(f\le-2/3\) on a sequence of whole unit intervals tending to infinity.
\end{theorem}

The two sufficient conditions apply to every locally bounded \(\phi\ge1\); only the converses use eventual monotonicity. For \(\phi(u)=1+c\sqrt u\), every fixed \(c>0\) permits finite-type failure, while minimal type gives detection. The square-root slice \(\phi(u)=\sqrt{1+u}\), its two localization devices, and the fixed-coefficient width dichotomy are from \cite{unitpaper}. The Claude Opus 5.5 review in that supplement (finding F2) sketches subcritical unit detection and critical failure at any positive coefficient. Theorem~\ref{unit} treats the full eventual-monotonicity class, including envelopes whose ratio to \(\sqrt u\) has no limit.

\section{The general width classification}
Assume \(G\) is eventually continuous, strictly increasing and regularly varying with index \(p>0\), meaning \(G(ct)/G(t)\to c^p\) for every \(c>0\). It tends to infinity and has an inverse \(W=G^{-1}\) on a terminal interval. In the following theorem the envelope is nondecreasing and concave on the half-line, and sublinear in the sense \(\phi(u)=o(u)\). Constant envelopes are included. Define, for large \(U\),
\[
 R(U)=\phi(U)/W(U).
\]
\begin{theorem}[Width classification]\label{main}
Under these hypotheses, for every choice of positive widths \(H(U)\),
\[
\begin{array}{rcl}
\text{finite \(G\)-type: universal detection}&\iff&H(U)/R(U)\longrightarrow\infty,\\[2pt]
\text{minimal \(G\)-type: universal detection}&\iff&\liminf_{U\to\infty}H(U)/R(U)>0 .
\end{array}
\]
In the finite case, given any unbounded set on which \(H/R\) is bounded, one can choose left endpoints tending to infinity from that set and a single smooth example with \(a=1\), \(E\) entire, and \(f\le-2/3\) on every chosen window. In the minimal case the same conclusion holds on a subsequence of any sequence tending to infinity along which \(H/R\to0\). No regularity of \(H\) is required.
\end{theorem}

\para{A logarithmic example}
Take the concave envelope
\[
 \phi(u)=1+\int_1^{1+u}\frac{dv}{2\sqrt{v\log(\e v)}}\ \sim\sqrt{u/\log u}.
\]
The integrand is positive and decreasing. The equivalence follows by comparing derivatives at infinity. For \(G(t)=t^2\) we have \(R(U)\to0\), so every late unit interval detects the residue in finite type in the sense of \eqref{detect}. For \(G(t)=t^2\log(\e+t)\), substitution of \(t=c\sqrt{2U/\log U}\) gives \(G(t)/U\to c^2\); comparison at \(c=1\pm\eta\) gives \(W(U)\sim\sqrt{2U/\log U}\). Now \(R(U)\to1/\sqrt2\). Finite type admits negative whole unit intervals, and minimal type still detects. The limit describes arbitrarily late windows and gives no numerical onset for detection.

\para{How the two growth bounds meet}
At position \(U\) use frequency cutoff \(T=\tau W(U)\). A factor with bandwidth \(2T\) can suppress the tail outside a window of half-width \(h\) by an exponential in \(Th\). This must pay for the amplitude \(\exp(\phi(U))\). A second factor supplies about \(U\) integrations by parts, enough to pay the transform cost \(\exp(O(G(2T)))\) for small fixed \(\tau\). In minimal type any fixed \(\tau\) works. These different orders of choosing constants give the two endpoints. Conversely, we choose a polynomial of high frequencies that approximates the constant one across a short arc. Its coefficient sum fits the same amplitude budget, so subtracting twice this packet makes \(f\) negative across a whole window. The delicate point is controlling the sum of these packets at \emph{all} heights, even when successive windows have very different lengths.

\section{Detection by a positive average}\label{positive}
We give the kernel estimates from \cite{unitpaper} in a form allowing \(h\) to vary. Write \(X=U+h\), \(r=d/2\), \(T\to\infty\), \(Th\ge4\), and take
\[
 \mu=\lfloor Th/2\rfloor,\quad N=\lfloor rX/8\rfloor,\qquad
 K(v)=\sinc(Tv/\mu)^{2\mu}\sinc(rv/N)^{2N},\quad \sinc y=\sin(y)/y
\]
with \(\sinc 0=1\). Define \(I=\int_0^\infty(f(u)-a)\e^{-\delta(u-X)}K(u-X)\,du\), where \(0<\delta=o(1)\). Denote by \(A_X\) the maximum of \(1+|E|\) on radius-\(r\) circles about the segment \(\delta+i[-2(T+r),2(T+r)]\).
For all large \(X\) these circles lie in a single compact real substrip. We use the estimates
\begin{align}
 \int_{-1/T}^0 \e^{-\delta v}K(v)\,dv&\ge c_K/T,&
 \int_{|v|>h}K(v)\,dv&\le C_1\,4^{-\mu}/T,\label{mass}\\
 |I|&\le \e^{\delta X} A_X(\e/8)^N .\label{cancel}
\end{align}
Here \(c_K,C_1>0\) can be chosen independently of fixed choices of \(\tau\) and \(D\) below. On the central interval the sinc arguments have modulus at most \(1/\mu\) and \(r/(NT)\); using \(\sinc y\ge1-y^2/6\) for \(|y|\le1\) gives a common positive lower bound for the product, even for bounded \(\mu\). For the tail integrate \((\mu/(T|v|))^{2\mu}\). This gives \(2h(\mu/(Th))^{2\mu}/(2\mu-1)\), yielding \eqref{mass} since \(Th<2(\mu+1)\).

For \eqref{cancel}, let \(Q\) be the convolution of \(2\mu\) uniform probabilities on \([-T/\mu,T/\mu]\) and \(2N\) on \([-r/N,r/N]\). Its characteristic function is \(K\) and its support lies in \([-2(T+r),2(T+r)]\). Symmetry and absolute convergence on \(\Re z=\delta\) give the exact identity
\[
 I=\e^{\delta X}\int \e^{itX} E(\delta+it)\,dQ(t).
\]
Indeed \(K(u-X)=\int \e^{-it(u-X)}\,dQ(t)\), and subtraction of \(a\) removes the pole. The distributional derivative of a narrow uniform density is the difference of its endpoint atoms times \(N/(2r)\). Placing each of \(j\le N\) derivatives on a distinct narrow factor shows \(D^j Q\) is a measure of total variation at most \((N/r)^j\). Put \(F(t)=E(\delta+it)\). By Cauchy's estimate \(|F^{(k)}|\le A_X k!r^{-k}\) on the support. The distribution \(D^N(FQ)\) is the finite sum of measures \(\binom Nj F^{(N-j)}D^jQ\). Pairing it with \(\e^{itX}\) multiplies the original integral by \((-iX)^N\). A smooth cutoff equal to one near the compact support justifies this pairing. Hence
\[
 |I|\le \e^{\delta X} A_X\,\frac{N!}{(rX)^N}\sum_{j=0}^N\frac{N^j}{j!}
       \le \e^{\delta X} A_X(\e/8)^N ,
\]
using \(N!\le N^N\) and \(N\le rX/8\).

\para{Fitting the average to the envelope}
To prove sufficiency in Theorem~\ref{main}, take \(h=D\phi(U)/W(U)\) and \(T=\tau W(U)\). Both \(D,\tau>0\) will be fixed before passage to the limit. We have \(h=o(U)\), \(X/U\to1\), and \(1\le\phi(X)/\phi(U)\le X/U\) by concavity and \(\phi(0)\ge0\). Let \(q\ge0\) be any supporting slope at \(X\), so \(\phi(u)\le\phi(X)+q(u-X)\) and \(qX\le\phi(X)\). Take \(\delta=q+1/X\). The extra \(1/X\) places the integration line in the half-plane of absolute convergence even for a constant envelope. We have \(\delta=o(1)\), \(\delta X\le\phi(X)+1=o(U)\), and
\begin{equation}\label{tilt}
 |f(u)-a|\e^{-\delta(u-X)}\le (C+a)\exp(\phi(X)+1)\qquad\text{for almost every }u\ge0.
\end{equation}

By monotonicity and regular variation,
\(G(2T+3r)/U\to(2\tau)^p\) (squeeze between two fixed multiples of \(W(U)\)).
In finite type there is a \(B\), independent of \(D,\tau\), with \(\log A_X\le O(1)+B G(2T+3r)\). In minimal type \(\log A_X=o(U)\) for every fixed \(\tau\): split the heights at a fixed cutoff, use compactness below it and then an arbitrarily small multiple of \(G\) above it. Choose \(\tau\) small in finite type so \(B(2\tau)^p<(r/8)\log(8/\e)\). In minimal type keep \(\tau\) free. Thus \eqref{cancel} gives \(|I|\le\exp(-c_2 U)=o(1/T)\) for some \(c_2>0\). For the last comparison, iteration of \(G(2t)/G(t)>2^{p/2}\) at large \(t\) gives \(\log W(U)=O(\log U)\).

Fix \(\varepsilon>0\). If the whole subwindow has \(f\le a-\varepsilon\) almost everywhere, its central mass contributes at most \(-c_K\varepsilon/T\); the remaining tilted kernel is nonnegative, so the rest contributes at most zero. By \eqref{mass} and \eqref{tilt} the absolute contribution from its exterior is at most \(C_3\exp(\phi(X))4^{-\mu}/T\), with \(C_3=\e(C+a)C_1\). Make this less than \(c_K\varepsilon/(2T)\) for all large \(U\): indeed \(\mu\ge\tau D\phi(U)/2-1\), \(\phi(X)\le2\phi(U)\) eventually and \(\phi(U)\ge1\). A sufficiently large fixed product \(\tau D\) works even when \(\phi\) is bounded. In finite type increase \(D\) after fixing \(\tau\); \(2h\le H\) eventually because \(H/R\to\infty\). In minimal type fix \(2D<\liminf H/R\) first and then increase \(\tau\). The negative upper bound on \(I\) contradicts \eqref{cancel}, proving detection.

\para{Unit sufficiency without concavity}
For Theorem~\ref{unit} take \(h=1/2,\ X=U+1/2,\ T=\tau\sqrt X\). If \(\phi=o(\sqrt u)\), for every \(\kappa>0\) we have \(|f(u)-a|\le C_\kappa\exp(\kappa\sqrt{1+u})\) almost everywhere. If \(\phi=O(\sqrt u)\) this holds for some fixed \(\kappa\). Take \(\delta=\kappa/(2\sqrt{1+X})\); tangency gives \eqref{tilt} with right side \(C_\kappa\exp(\kappa\sqrt{1+X})\). As \(\mu=\lfloor T/4\rfloor\), the tail is \(o(1/T)\) if \(\kappa<\tau\log(4)/4\). In finite type, \(\log A_X\le (4B\tau^2+o(1))X\) and \(\delta X=O(\sqrt X)\). Choose \(4B\tau^2<(r/8)\log(8/\e)\). Equation~\eqref{cancel} now gives \(I=o(1/T)\), and we can choose \(\kappa\) small enough for the tail estimate. In minimal type fix \(\kappa\) first, then choose \(\tau>4\kappa/\log4\); here \(\log A_X=o(X)\) for each fixed \(\tau\). An almost-everywhere shortfall on the unit interval would give \(I\le-c_K\varepsilon/T+o(1/T)\) in either case.

\section{Smooth counterexamples on the prescribed windows}\label{negative}
Here is the construction common to both theorems. Choose centers \(U_{n+1}>3U_n\), lengths \(L_n=o(U_n)\) and integer degrees \(1\le m_n=o(U_n)\). We can discard any finite head. Write \(U,L,m\) for these parameters on one block. The polynomial from \cite{unitpaper},
\[
 P_m(z)=z^m\sum_{j=0}^{m}{m+j-1\choose j}(1-z)^j ,
\]
has frequencies \(m,\ldots,2m\). Its coefficient norm is at most \(2^m\sum_{j=0}^m\binom{m+j-1}j=2^m\binom{2m}m\le8^m\). Yet \(P_m\) is close to the constant one near \(z=1\). It truncates the series for \(z^{-m}\) times \(z^m\). Bounding each omitted binomial coefficient by \(2^{m+j}\) gives
\[
 |1-P_m(z)|\le 2^m\sum_{j>m}4^{-j}=2^{-m}/3\quad (|z|=1,\ |1-z|\le1/8).
\]
For example \(P_1=2z-z^2=1-(1-z)^2\).

Let \(w_U\) be the convolution of the indicator of \([U-U/8,U+U/8]\) with \(k=\lfloor U/8\rfloor\) uniform probabilities on \([-1/2,1/2]\) and a fixed smooth probability density supported there. The total smoothing radius is at most \(U/16+1/2\). Hence \(0\le w_U\le1\), its support lies in \([3U/4,5U/4]\), and \(w_U=1\) throughout \([U,U+L]\) once \(L+1/2\le U/16\). Put
\[
 b_n(u)=-2w_U(u)\Re P_m\!\left(\exp\!\left(\frac{i(u-U-L/2)}{8L}\right)\right),
 \qquad f(u)=1+\sum_n b_n(u).
\]
The supports are disjoint and locally finite, so \(f\) is real and smooth. The angle on the window is at most \(1/16\) in modulus, whence \(f\le 1-2(1-2^{-m}/3)\le-2/3\), including at its endpoints. On the support \(|b_n|\le2\cdot8^m=\exp(o(U))\) along the sequence. This and geometric spacing justify termwise Laplace integration for \(\Re z>0\).

\para{Controlling the regular part on a strip}
Every frequency \(\nu\) on a block satisfies
\(\Omega_n\le|\nu|\le2\Omega_n\), where \(\Omega_n=m/(8L)\). Fix \(B>0\) and \(|\Re z|\le B\), \(t=\Im z\). The crude bound
\[
 |\Lapl b_n(z)|\le\int |b_n(u)|\e^{Bu}\,du
 \le U\,8^{m_n}\e^{5BU/4}\le\exp(C_B(1+U))
\]
uses a single \(C_B\) for every block: \(m_n/U_n\to0\), and enlarging \(C_B\) covers the finite head. For \(|t|\le\Omega_n/2\) there is an extra factor for each of the \(k\) unit boxes. Indeed at \(\zeta=z-i\nu\) its bilateral Laplace transform is \((\exp(\zeta/2)-\exp(-\zeta/2))/\zeta\), of modulus at most \(4\e^{B/2}/\Omega_n\). The rectangle costs at most \((U/4)\exp(9BU/8)\); the remaining smooth probability costs at most \(\exp(B/2)\). The center shift contributes a phase of modulus one. Writing \(2\Re P_m=P_m+\overline{P_m}\) gives two bands of signed frequencies with total absolute coefficient sum at most \(2\cdot8^m\). Summation gives, with a possibly enlarged \(C_B\),
\begin{equation}\label{far}
 |\Lapl b_n(z)|\le\exp(C_B(1+U))\bigl(4\e^{B/2}/\Omega_n\bigr)^k
 \qquad (|t|\le\Omega_n/2).
\end{equation}
The notation \(\Lapl b_n\) here agrees with the bilateral transform since the final support is positive. If \(\Omega_n\to\infty\), the logarithm of the bound in \eqref{far}, divided by \(U_n\), tends to \(-\infty\) since \(k/U_n\to1/8\). Hence beyond a fixed index depending on the strip and construction, \(|\Lapl b_n(z)|\le\e^{-U_n}\) whenever \(|t|\le\Omega_n/2\). Geometric spacing makes this majorant summable, and on each compact set all sufficiently late blocks meet the height condition. Thus \(\sum_n\Lapl b_n\) converges normally on compact sets to an entire \(E\), and \eqref{transform} holds with \(a=1\). At every height the sum over \(\Omega_n>2(1+|t|)\) is bounded by one constant depending only on the strip and the construction.

It remains to control the blocks with \(\Omega_n\le2(1+|t|)\), where the box factor could be useless. If \(\Omega_n\ge c_0 W(U_n)\), their centers satisfy \(U_n\le G(2(1+|t|)/c_0)=O(G(|t|))\), ignoring a finite head. Geometric spacing gives at most \(O(\log(2+G(|t|)))\) such centers. The crude exponential bound above therefore gives \(M_{[-B,B]}(t)=O_B(G(|t|))\) for the entire regular part.

For minimal type suppose \(\Omega_n/W(U_n)\to\infty\). Given \(A>0\), omit a fixed finite head so that \(\Omega_n\ge A W(U_n)\). The transforms of the omitted compactly supported functions are uniformly bounded in height on this strip. Each remaining center in the second group satisfies \(U_n\le G(2(1+|t|)/A)\). Regular variation gives
\[
 \limsup_{|t|\to\infty}\frac{M_{[-B,B]}(t)}{G(|t|)}\le C_B (2/A)^p .
\]
Here the logarithm of the number of centers contributes zero in the limit; the constant \(C_B\) in the crude bound was fixed before \(A\). Sending \(A\) to infinity proves minimal type. This split never orders the frequencies of different blocks.

\para{Choosing degrees for Theorem~\ref{main}}
On a bad subsequence \(H(U)/R(U)\) is bounded in the finite case and tends to zero in the minimal case. Thin it to the required spacing. Put \(L=H(U)\), so \(L=o(U)\), and take \(m=\max(1,\lfloor\phi(U)/8\rfloor)\). For \(u\) on the support, concavity and monotonicity give \(\phi(u)\ge3\phi(U)/4\). Since \(m\log8\le(1+\phi(U)/8)\log8\), one constant bounds \(|f(u)|\exp(-\phi(u))\) everywhere. Moreover \(m\ge\phi(U)/16\), including when \(\phi\) is bounded. Hence
\[
 \Omega_n/W(U_n)\ \ge\ R(U_n)/(128L_n).
\]
This gives exactly the positive lower bound or divergence used above. The constructed function violates \eqref{detect}, completing Theorem~\ref{main}.

\para{Choosing centers for Theorem~\ref{unit}}
If \(\phi\) fails to be \(o(\sqrt u)\), choose \(v_n\to\infty\) with \(\phi(v_n)\ge c\sqrt{v_n}\). If it fails to be \(O(\sqrt u)\), choose the ratio tending to infinity. Thin the sequence geometrically and take \(U_n=2v_n,\ L_n=1\). Its packet support lies wholly to the right of \(v_n\), where \(\phi(u)\ge\phi(v_n)\). Choose
\[
 m_n=\max\!\left(1,\left\lfloor\min\{\phi(v_n)/8,U_n^{3/4}\}\right\rfloor\right).
\]
The cap ensures \(m_n=o(U_n)\) even for superlinear envelopes. The coefficient cost again fits \(C\e^{\phi(u)}\). The quotient \(m_n/\sqrt{U_n}\) is bounded below by a positive constant in the first case and tends to infinity in the second, since \(U_n^{3/4}/\sqrt{U_n}\to\infty\). Apply the strip bounds with \(W(U)=\sqrt U\). These choices finish Theorem~\ref{unit}. Its negative assertion selects the centers after inspecting the envelope.

\section{Comparison with earlier results}
Theorem~\ref{main} specializes to the variable-width theorem of \cite{unitpaper} when \(\phi(u)=\sqrt{1+u}\) and \(G(t)=t^2\). The power law \(R(U)=\phi(U)U^{-1/p}\) already occurred in an earlier working manuscript in this investigation. The present result treats positive-index regularly varying \(G\), including the logarithmic example, and gives proofs of the converses with prescribed widths. It uses the polynomial and the two-sinc kernel of the square-root paper.

Fourier localization for Tauberian remainders is classical. Frennemo \cite[Theorems~1--2 and (4.1)]{frennemo} obtains inverse-scale bounds for a bounded signal from a convolution remainder and control of short increments. Korevaar \cite[Ch.~VII, pp.~343--344]{korevaar} describes the role of reciprocal-kernel growth in this method. Ganelius's Theorem~2.1 \cite[p.~18]{ganelius} yields an inverse-scale pointwise remainder for a bounded function \(b\) on the line. It assumes a convolution \(K*b=O(\exp(-V(x)))\), controlled increments of \(b\) over lengths \(1/V(x)\), and exponential strip growth of the reciprocal Fourier transform of \(K\). Here the strip bound is on the transform of the unknown after its pole is removed. For instance, the centered primitive
\[
 S(x)=\int_0^x(f(u)-a)\,du-E(0)
\]
has transform \((E(z)-E(0))/z\), but the envelope alone gives an increment bound over an interval of length \(\ell\) of order \(\ell\exp(\sup\phi)\). Ganelius's small-increment hypothesis at that same width is additional information. His \S7.1 describes a complex Laplace estimate for a polynomially bounded input and its primitive, and his Theorem~8.2 assumes gaps in the exponents of a Dirichlet series. Neither supplies the prescribed intervals of negative values in our converse. This comparison concerns the accessible statements; some later results in Chapters~3 and~7 were unavailable for direct comparison.

Debruyne's quantified Ingham--Karamata theorem \cite[Theorems~1.3 and 2.1]{deb} also applies to primitives. For bounded \(f\), the inverse-bandwidth scale has classical antecedents. For growing \(f\), the amplitude term in his (2.9) has the scale \(\exp(\phi)\) divided by the frequency cutoff when the auxiliary Tauberian hypotheses hold. In particular, his (2.3) bounds increments of the auxiliary primitive. Concavity and sublinear growth of \(\phi\) alone need not imply that bound for the primitive of \(\exp(\phi)\). Outside its scope we compare only the model terms. Our estimate \eqref{mass} absorbs the amplitude exponentially in the width times the cutoff. His Theorem~5.1 gives a barrier for a uniform decay rate of the primitive. It does not prescribe a sign for its derivative throughout a given sequence of windows. The corresponding Wiener--Ikehara estimate has its own increment hypothesis \cite[\S2.3, (T.6), and Theorem~2.1]{wi}. Popov and Chainikov \cite[Corollary~3 and Example~2]{pc} construct gaps for a signed jump measure at selected scales; the transform in their example has an essential singularity at zero. Zero-free arcs for trigonometric polynomials with a specified frequency band were studied by Kozma and Oravecz \cite[Theorem~2]{ko}. Our use of such an arc also requires a coefficient budget and uniform strip bounds after summing infinitely many blocks.

\section{Scope, further extensions, and assurance}
The unit converse uses persistence of a large envelope to the right of each selected \(v_n\). Tall peaks alone can give a different answer. On a background \(\phi=1\), place triangular bumps of height \(n\) in \([n,n+\exp(-n^2)]\). The normalized envelope has unbounded essential upper limit. Nevertheless, clipping \(f\) to \([-C\e,C\e]\) removes a function with finite absolute exponential moments of every order, by summability of \(\exp(-n^2+O_B(n))\) for each weight \(\exp(Bu)\). Its transform is entire and its integral over a late unit interval tends to zero. The bounded clipped function has the same residue. Its centered primitive, using its own regular part at zero, is Lipschitz with transform holomorphic through the imaginary axis. The classical Ingham--Karamata theorem \cite[Theorem~1.1]{deb} makes this primitive tend to zero. Differencing gives unit integrals tending to \(a\) for the original \(f\). A criterion for arbitrary nonmonotone envelopes would therefore have to account for the duration of their peaks. Spectral gauges of index zero and sharp constants for a fixed transform bound are other open directions here.

Both theorems are candidate results supported by written proofs under the author's own \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), version 2.6, editorial edition 2 \cite{aimr}. Robert Barritz directed the investigation. Claude Fable proposed the original window question. Codex (OpenAI, GPT-6) developed the proofs, text and checks. Claude Opus 5.5 reconstructed both theorems in private Revision~1; its earlier contribution to the unit case is identified in Section~1. GPT-6 Astra Pro reconstructed both theorems in the Version~1 review copy. No qualified human mathematical reading is documented.

The proofs use elementary complex and Fourier analysis; the narrow-peak example additionally uses the classical theorem cited above. Python exact integer and rational arithmetic checks selected finite parameters and polynomial cases. The companion \texttt{laplace-envelope-v1-support.zip} contains the sources, reproduction commands, claim map, and the Verification and Reproducibility Report at \texttt{verification/report.pdf}. Original material is dedicated under CC0 1.0 Universal. Third-party works retain their respective rights. Corrections identifying the edition and claim may be sent to the author through \url{https://tally.so/r/XxVr7O}.


\begin{thebibliography}{9}
\bibitem{unitpaper} R.~Barritz, \emph{Detecting a positive Laplace pole on unit intervals}, Version~1 (2026), Theorems~1--2 and public support, Claude Revision~1 review, finding F2. \href{https://doi.org/10.5281/zenodo.24537519}{doi:10.5281/zenodo.24537519}.
\bibitem{frennemo} L.~Frennemo, On general Tauberian remainder theorems, \emph{Math. Scand.} \textbf{17} (1965), 77--88. \href{https://doi.org/10.7146/math.scand.a-10765}{doi:10.7146/math.scand.a-10765}.
\bibitem{korevaar} J.~Korevaar, \emph{Tauberian Theory: A Century of Developments}, Springer, 2004, Chapter VII. \href{https://doi.org/10.1007/978-3-662-10225-1_7}{Chapter DOI}.
\bibitem{ganelius} T.~H.~Ganelius, \emph{Tauberian Remainder Theorems}, Lecture Notes in Mathematics 232, Springer, 1971. \href{https://doi.org/10.1007/BFb0059948}{doi:10.1007/BFb0059948}.
\bibitem{deb} G.~Debruyne, A general quantified Ingham--Karamata Tauberian theorem, \emph{Adv. Math.} (2026), 110920. \href{https://arxiv.org/abs/2411.03809v1}{arXiv:2411.03809v1}; \href{https://doi.org/10.1016/j.aim.2026.110920}{journal version}.
\bibitem{wi} G.~Debruyne, \emph{A general quantified Wiener--Ikehara theorem} (2026). \href{https://arxiv.org/abs/2610.31016v1}{arXiv:2610.31016v1}.
\bibitem{pc} A.~Yu.~Popov and Yu.~S.~Chainikov, Analogues of Tauberian theorems for the Laplace transform, \emph{Izv. Math.} \textbf{66} (2002), 1219--1242. \href{https://doi.org/10.1070/IM2002v066n06ABEH000412}{doi:10.1070/IM2002v066n06ABEH000412}.
\bibitem{ko} G.~Kozma and F.~Oravecz, On the gaps between zeros of trigonometric polynomials, \emph{Real Anal. Exchange} \textbf{28} (2002/03). \href{https://arxiv.org/abs/math/0601021}{arXiv:math/0601021}.
\bibitem{aimr} R.~Barritz, \emph{AI Assisted Mathematical Research Public Release Standard}, version 2.6, editorial edition 2 (2026). \href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.
\end{thebibliography}
\end{document}